\documentclass[10pt]{article}
\usepackage[a4paper,margin=.94in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\definecolor{ink}{RGB}{19,57,85}
\definecolor{sea}{RGB}{0,100,101}
\usepackage[colorlinks=true,allcolors=sea,pdfauthor={Jiahe Ying},
 pdftitle={Lefschetz criteria and Hilbert functions for binomial Macaulay dual generators}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\m}{\mathfrak m}
\newcommand{\one}{\mathbf 1}
\newcommand{\B}{\mathcal B}
\newcommand{\HH}{\mathcal H}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Dil}{\operatorname{Dil}}
\newcommand{\Rees}{\operatorname{Rees}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Lefschetz criteria and Hilbert functions\\[3pt] for binomial Macaulay dual generators\par}
\medskip
{\large Jiahe Ying\par}
\vspace{2pt}
{\small School of Physics, Peking University\par}
\end{center}
\begin{abstract}
We give necessary and sufficient conditions on the exponents of a homogeneous binomial for its apolar algebra to have the weak or strong Lefschetz property in characteristic zero. The test uses the divisors of the common monomial. For fixed common part it runs in polynomial time in the bit length of the exponents. In five variables the weak property alternates along an affine integer family, so no finite Boolean combination of polynomial inequalities can decide it in general. When at most two variables are shared, both criteria reduce to linear inequalities. We also prove strict growth up to a central plateau for every binomial Hilbert function and compute its height and width. In every fixed embedding dimension at least four the middle rank defect and the gap between the Dilworth number and the Hilbert maximum can simultaneously attain their optimal growth orders.
\end{abstract}
\section{An exponent criterion}
Altafi, Dinu, Masuti, Mir\'o-Roig, Seceleanu and Villamizar~\cite[Section 4, question (2)]{Open} ask which exponents of a binomial Macaulay dual generator give the weak or strong Lefschetz property. Their question (3) asks for bounds on the height and width of the Hilbert function. We give a finite arithmetic criterion for (2) and exact formulas for (3). The field in the original questions has characteristic zero. Our Hilbert function formulas also hold for divided powers over arbitrary fields.

Let $x^\nu\circ X^{[\gamma]}=X^{[\gamma-\nu]}$ denote contraction, with a negative exponent giving zero. Consider
\begin{equation}\label{form}
 F=X^{[m+P]}-cX^{[m+Q]},\qquad |P|=|Q|=D>0,\quad P_lQ_l=0,\quad c\in K^\times.
\end{equation}
Exponent vectors are nonnegative integral unless indicated otherwise. Inequalities between them are coordinatewise, and $|u|=\sum_l u_l$. Write $M=|m|$, $d=M+D$ and $A=A_F=K[x_1,\ldots,x_n]/\Ann(F)$. In characteristic zero ordinary differentiation gives the same problem after a change of the nonzero coefficient. We sometimes omit divided-power brackets, with products of dual monomials denoting addition of exponents. The pairing in complementary degrees is perfect by contraction to a scalar.

The weak Lefschetz property (WLP) asks that a single linear form give maximal rank between all consecutive degrees. The strong Lefschetz property (SLP) asks the same for all powers of one form. In characteristic zero it suffices to test a general linear form. Put
\[
 \mathcal D_a=\{z:0\le z\le m,\ |z|=a\},\qquad H_a=|\mathcal D_a|,\qquad
 B=\prod_l(m_l+1),\qquad h_i=\dim A_i .
\]
The $\mathcal D_a$ are the degree layers of the common monomial's divisors. Invalid layers are empty.

\begin{theorem}[Exponent criterion]\label{criterion}
Assume characteristic zero. For $i<j$ either complementary ($i+j=d$) or middle adjacent ($i=\lfloor(d-1)/2\rfloor$, $j=i+1$), put
\[
 \rho=H_{j-D}-H_{i-D}.
\]
Construct the rational polynomial array $C_{ij}$ by~\eqref{kernel}--\eqref{resrow} below. Define $e_s(C)$ as the sum of the squares of all coefficients of all order-$s$ minors, with $e_0=1$. Then
\begin{equation}\label{class}
 \dim\ker(\ell^{j-i}:A_i\to A_j)
       =\rho-\max\{s:e_s(C_{ij})>0\}
\end{equation}
for general $\ell$. A test passes if $\rho=0$ or $e_\rho(C_{ij})>0$.
\renewcommand{\labelitemi}{$\bullet$}\begin{itemize}\setlength{\itemsep}{1pt}
\item WLP holds exactly when the middle adjacent test passes.
\item SLP holds exactly when all complementary tests with $0\le i\le M$ and $2i<d$ pass.
\end{itemize}
The criterion uses only the exponents. Its bit cost is polynomial in $B$ and the input length. When each of $P,Q$ has at least two nonzero coordinates, for fixed $n$ the middle array has $O((M+1)^{n-2})$ rows and columns. If $P$ or $Q$ has singleton support then SLP always holds.
\end{theorem}

The idea is to undo multiplication separately on each monomial. The resulting preimages must agree on the common divisors, up to the cancellations between the two terms. In even socle degree a preimage at the middle need not exist, which gives a second obstruction. Lemma~\ref{obst} identifies both obstructions on a quotient of dimension $\rho$.

The mixed Hessian criterion recalled in~\cite[Theorem 2.4]{Open} and direct multiplication tests such as~\cite[Example 4.13]{KMRR} apply more broadly. Here the two large monomial algebras are eliminated. For example, no complementary test is needed past $M$ even when $d$ has hundreds of digits. The array can be evaluated by ordinary rational elimination, without expanding minors. Its size may grow rapidly when the common part grows. We give three consequences of the reduction. With the common part and supports fixed, the fraction of pairs of positive compositions failing SLP is $O(D^{-2})$, and this is sharp (Theorem~\ref{density}). With five variables, WLP can alternate along an affine family, ruling out a finite description by polynomial inequalities (Theorem~\ref{parity}). In contrast, when at most two variables are shared, Theorem~\ref{binary} gives linear inequalities for both properties.

\subsection{The arithmetic rule}
Set $k=j-i$, $\epsilon=d-i-j$, $q=j-D$, $t=i-D$. We have $\epsilon=0$ except for the even middle test, where $(\epsilon,k)=(1,1)$. For $\rho=0$ use the empty array of rank zero. Fix a coordinate with $P_1>0$ after renumbering. The column labels are
\[
 Z=\{z\in\mathcal D_q:z_1<k\}.
\]
Use multi-index factorials and binomial coefficients, with $e_l$ now denoting the $l$-th coordinate vector. For $|u|=|v|=i$ and $0\le u,v\le A_0$ with $|A_0|=d$, put
\begin{equation}\label{kernel}
 K_{A_0}(u,v)=
 \frac{A_0!}{(d-2i-1)!\,u!\,v!}
 \sum_{a\le u}
 \frac{(-1)^{i-|a|}}{d-i-|a|}
 \binom{u}{a}\frac{\binom{A_0-v}{a}}{\binom{A_0}{a}} .
\end{equation}
Use zero for invalid $u,v$. For $R=P,Q$ and $z\in Z$ put
\begin{equation}\label{valuesV}
 V_R(u,z)=
 \begin{cases}
 K_{m+R}(u,m-z)&\epsilon=0,\\
 \sum_l K_{m+R}(u,m-z-e_l)&\epsilon=1.
 \end{cases}
\end{equation}

Call $a$ an endpoint if $0\le a\le m$, $a+P\not\le m$ and $a\ge h(a)P$, where
$h(a)=\min_{Q_l>0}\lfloor(m_l-a_l)/Q_l\rfloor$. For each endpoint $a\in\mathcal D_{M-i}$ such that $a-ke_1$ is not an endpoint, include the following row using an indeterminate $\lambda$.
\begin{equation}\label{chainrow}
 C_{a,z}=\sum_{l=0}^{h(a)}\lambda^l
 \big(V_P(m-a^{(l)},z)-\lambda V_Q(m-a^{(l)},z)\big),\qquad a^{(l)}=a+l(Q-P).
\end{equation}
Only if $\epsilon=1$, append two more sets of rows, indexed by $R=P,Q$ and $z'\in Z$,
\begin{equation}\label{resrow}
 C_{(R,z'),z}=\mathbf 1_{z=z'}-\sum_l V_R(R+z'-e_l,z).
\end{equation}
These last rows check whether preimages exist. Omitting them can give the wrong answer in even degree.

\paragraph{Evaluation.}
If $h$ bounds the entry degrees in $\lambda$, the maximum rank at $1,2,\ldots,1+h\rho$ equals the maximum order in~\eqref{class}, since a nonzero order-$s$ minor has degree at most $hs$ and $s\le\rho$. One can stop when rank $\rho$ occurs. When $D>M$ omit the factor $(m+R)!/(d-2i-1)!$ in~\eqref{kernel}. Indeed in any nonempty test then $\epsilon=0$, all endpoints have $h(a)=0$, and this only rescales the array and its indeterminate by nonzero constants.

\subsection{Peak shape and the size of failure}
Write $r=|\supp P|$, $s=|\supp Q|$, $S=\max h_i$ and $N=\#\{i:h_i=S\}$. For $j=\lfloor(d-1)/2\rfloor$ let $\delta(A)$ be $\min(h_j,h_{j+1})$ minus the rank of $\ell:A_j\to A_{j+1}$ for general $\ell$, over an infinite extension if needed. For binomials this equals the kernel dimension by Theorem~\ref{main}(1). The Dilworth number is $\Dil(A)=\max_{I\subseteq A}\dim_K I/\m I$ over ideals of $A$, with $\m=A_{>0}$. Powers of $\m$ give $\Dil(A)\ge S$. Equality is the Sperner property.

\newpage
\begin{theorem}\label{main}
For the binomials in~\eqref{form} the following hold.
\begin{enumerate}\setlength{\itemsep}{2pt}
\item Over every field, $h$ increases strictly up to a central interval of maxima and decreases strictly afterwards. Equations~\eqref{pos} and~\eqref{peaks} give $h,S,N$ in terms of the exponents.
\item In characteristic zero, if $\min(r,s)=1$, every such algebra has SLP.
\item Fix $r,s\ge2$ and $n\ge r+s$. For every sufficiently large $d$ there are examples of embedding dimension $n$ with
\[
 \delta(A)=\Theta(d^{n-2}),\qquad \Dil(A)-S=\Theta(d^{n-1}).
\]
Both orders are best possible even among all standard graded Artinian algebras of embedding dimension $n$ and top degree $d$. In characteristic zero each example has the same Hilbert function as a standard graded Artinian Gorenstein algebra with SLP.
\end{enumerate}
\end{theorem}

In particular the same support-size condition characterizes a universal guarantee of WLP and of SLP in characteristic zero. Coprime terms already give SLP~\cite[Lemma 3.2]{ADF}. We make no assertion that the SLP realization in part~(3) has a binomial dual generator.

\paragraph{Previous work.}
Altafi et al.~\cite[Proposition 3.3 and Theorems 3.4 and 5.3]{ADF} give a connected-sum formula when neither reduced term divides the common part, a WLP result for small common part and SLP in codimension three. Part~(2) extends the latter conclusion to arbitrarily many variables. The complete-intersection case has also been studied in~\cite{DG,Sh}. We impose no complete-intersection hypothesis. The companion manuscript~\cite{Ying} addresses minimal resolutions for the same input. No result from that manuscript is used here.

In characteristic zero, Mir\'o-Roig~\cite{MR} proved that three consecutive maxima imply WLP for Artinian Gorenstein algebras in codimension three. Theorem~\ref{scale} gives failures in every codimension from four on, with any prescribed number of consecutive maxima and with just two dual terms.

Ikeda~\cite[Examples 4.3 and 4.4]{Ikeda} discusses idealizations with an unbounded gap $\Dil(A)-S$ as embedding dimension grows and a four-variable example with a positive gap. We keep embedding dimension fixed, compute both invariants and the multiplication ranks, and obtain the largest possible growth orders within a single Hilbert function. The key is a square-zero ideal equal to its own annihilator. It pairs a growing quotient with a shrinking subspace. These changes cancel in dimension and obstruct maximal rank.

\section{Proof of the criterion}
For a corner $\gamma$ let $T(\gamma)=K[x]/(x_l^{\gamma_l+1}:1\le l\le n)$, called its box algebra. Use $T=T(m)$, $E_R=T(m+R)$, $E=E_P\oplus E_Q$, and let $L=\sum_l x_l$ act on each. Write $\pi_R:E_R\to T$ for the quotient and $I_R:T\to E_R$ for the injection $z\mapsto x^Rz$, raising degree by $D$. Both commute with $L$.

\subsection{Removing the two boxes}
A diagonal change of variables takes a linear form with nonzero coefficients to $L$. The new inverse coefficient of the binomial is a nonconstant Laurent monomial in these coefficients times $c^{-1}$. Its values are Zariski dense. Thus we may keep $L$ fixed and work over $K(\lambda)$ with dual generator $\lambda X^{[m+P]}-X^{[m+Q]}$. Define
\[
 \pi(u,v)=\pi_Pu-\pi_Qv,\qquad Gz=(I_Pz,\lambda I_Qz),\qquad
 U=\pi G=x^P-\lambda x^Q,\qquad N=\ker(U:T\to T).
\]
Here and below a monomial in an operator denotes multiplication.
\begin{lemma}\label{fib}
For the rescaled generator over $K(\lambda)$, as graded spaces with $L$-action, $A\simeq\ker\pi/GN$, where $GN$ in degree $j$ means $G N_{j-D}$.
\end{lemma}
\begin{proof}
The simultaneous image of the polynomial ring in $E$ consists of pairs agreeing on common monomials, precisely $\ker\pi$. Cancellation of the two contractions can occur only on dual monomials dividing $X^{[m]}$. The corresponding operators in the two boxes must therefore be $x^Pz$ and $\lambda x^Qz$ for the same $z\in T$, by complementation in each box. Such a pair belongs to $\ker\pi$ exactly for $z\in N$.
\end{proof}

For $i,j$ in Theorem~\ref{criterion} let $R_0:E_j\to E_i$ be the blockwise left inverse
\[
 R_0=(L^{d-2i}:E_i\to E_{d-i})^{-1}L^\epsilon .
\]
The inverse exists by the monomial complete-intersection theorem~\cite[Theorem 1.1 and Proposition 2.3]{Cook}. In particular $L^k:E_i\to E_j$ is injective. Also $L^k:T_t\to T_q$ is injective since $t+q=M-D-\epsilon\le M$, proving $\rho\ge0$.

\begin{lemma}\label{obst}
The kernel in~\eqref{class} is isomorphic to the space of classes $[z]\in T_q/L^k T_t$ satisfying
\begin{equation}\label{obs}
 (1-L^kR_0)Gz=0,\qquad \pi R_0Gz\in U T_t .
\end{equation}
\end{lemma}
\begin{proof}
A class represented by $w\in(\ker\pi)_i$ in the kernel has $L^k w=Gz$ for a unique $z\in N_q$. Replacing $w$ by $w+Gy$ with $y\in N_t$ adds $L^ky$ to $z$. If $z=L^k y$ for some $y\in T_t$, injectivity on $E_i$ forces $w=Gy$ and hence $y\in N_t$. This proves injectivity of the assignment. Both conditions in~\eqref{obs} are invariant under any such change by $L^kT_t$. Conversely, for a lift satisfying~\eqref{obs} write $\pi R_0Gz=Uy$. Then $w=R_0Gz-Gy$ belongs to $\ker\pi$ and $L^kw=G(z-L^ky)$. Applying $\pi$ shows $z-L^ky\in N_q$, as needed.
\end{proof}

\subsection{An explicit inverse and the two boundary restrictions}
We verify~\eqref{kernel}. In the box of corner $A_0$, define the lowering operator
\[
 \partial x^u=\sum_l u_l((A_0)_l-u_l+1)x^{u-e_l}.
\]
The commutator $[\partial,L]$ acts by $d-2i$ on degree $i$. Put $p=d-2i$. The inverse of $L^p$ between complementary degrees is
\begin{equation}\label{inverse}
 \sum_{s=0}^i \frac{(-1)^s\binom{p+s-1}{s}}{((p+s)!)^2} L^s\partial^{p+s}.
\end{equation}
Indeed on degree $i$, commuting the factors gives
\[
 \partial^a L^b=\sum_{v=0}^{\min(a,b)}
 \binom av b^{\underline v}(p-b+a)^{\underline v} L^{b-v}\partial^{a-v},
\]
where underlining denotes falling factorials. This follows by induction on $a$ using the commutator. Multiply~\eqref{inverse} on the right by $L^p$. The coefficient of $L^j\partial^j$ for $0\le j\le i$ is $(j!)^{-2}[z^j](1+z)^p(1+z)^{-p}$. Terms with $j>i$ vanish. The result is the identity.

For an input $x^{A_0-v}$ the coefficient of $x^a$ after lowering by $p+s$ is
$(p+s)!\binom{A_0-v}{a}(A_0-a)!/v!$ for $|a|=i-s$. Raising to $x^u$ contributes $s!/(u-a)!$. Substitution gives~\eqref{kernel}. Consequently $V_R(u,z)$ is the coefficient at $x^u$ of $R_0 I_R x^z$ in the corresponding summand.

\paragraph{Columns and the even test.}
The labels $Z$ span $T_q/L^k T_t$ since the relation $L^k=0$ expresses a monomial divisible by $x_1^k$ through monomials with smaller first exponent. We need no independence assertion for this spanning set.

In complementary degrees the first equation of~\eqref{obs} is automatic. In the even middle test $j=d/2$, the operator $1-LR_0$ on each box is the projection onto $\ker L$ along $LE_{R,j-1}$. This projection is orthogonal for the diagonal inner product with squared monomial norms $u!/(m+R-u)!$. Indeed $\partial$ is adjoint to $L$, and the commutator on degree $j$ is zero, so $\|Lw\|=\|\partial w\|$ there. We can check this over the reals since the box matrices are rational.

The projected vectors for $z\in Z$ span the projection of $I_R T_q$, because the projection kills $I_R L T_t$. To test whether a projected vector vanishes it suffices to pair with $I_R x^{z'}$ for $z'\in Z$. After dividing by the monomial norm squared these are exactly~\eqref{resrow}. Positive definiteness proves the equality of kernels over the reals, hence over any characteristic-zero extension of the rationals. For the second summand the factor $\lambda$ is immaterial.

\paragraph{Rows from the common monomial.}
The orthogonal space of $UT_t$ under complementation in $T$ is $N_{M-i}$. A basis of $N$ in any degree consists of
\[
 n_a=\sum_{l=0}^{h(a)}\lambda^l x^{a+l(Q-P)}
\]
for the endpoints in that degree. To see this, start with a monomial of largest first exponent in a kernel vector. It must be killed by $x^P$, since a cancelling $x^Q$ term would require a larger first exponent. Each successive nonzero $x^Q$ image forces the next term with coefficient multiplied by $\lambda$. Disjointness of supports gives exactly $h(a)$ steps before that image becomes zero. Having enough $P$ factors for these steps means $a\ge h(a)P$. Subtract the resulting chain and repeat. Distinct endpoints give distinct leading monomials.

Under the first condition of~\eqref{obs}, $L^k\pi R_0Gz=Uz$. Therefore $\pi R_0Gz$ pairs to zero with $L^kN_{M-i-k}$. If $a-ke_1$ is an endpoint then $L^k n_{a-ke_1}$ has leading monomial $x^a$ in lexicographic order, with coefficient one. Triangular elimination leaves precisely the rows specified in~\eqref{chainrow} as a spanning test modulo this automatic orthogonality. Pairing explicitly gives that formula.

\begin{proof}[Conclusion of Theorem~\ref{criterion}]
The map from the free column space to $T_q/L^kT_t$ is onto, and the kernel of the array is exactly the preimage of~\eqref{obs}. Thus its rank is the codimension of that solution space, proving~\eqref{class}. The sum of coefficient squares detects nonzero rational polynomial minors. The middle and complementary tests characterize WLP and SLP by Gorenstein duality~\cite[Theorem 2.4 and Proposition 2.5]{Open}. For $i>M$ a complementary test has $q<0$. The singleton assertion has an independent proof in Section~\ref{sec:slp}.

For the dimension bound, assume both supports have size at least two and take coordinates $1,2$ in $\supp P$. Fix all exponents from the third onwards. The first exponent has at most $k$ choices for a column. For rows, $h(a)$ is fixed. A retained endpoint must have
\[
 h(a)P_1\le a_1<h(a)P_1+k\quad\text{or}\quad
 m_1-P_1<a_1\le m_1-P_1+k .
\]
Otherwise subtraction of $ke_1$ preserves the endpoint conditions. Each first exponent fixes the second one. There are at most $\binom{M+n-2}{n-2}$ choices for the other exponents. In a middle test $k=1$, giving the claimed bound including~\eqref{resrow}.

There are at most $M+1\le B$ complementary tests and at most $B$ labels per layer. Each sum in~\eqref{kernel} can be grouped by $|a|$ by multiplying the univariate polynomials with coefficients $\binom{u_l}{a_l}\binom{(A_0)_l-v_l}{a_l}/\binom{(A_0)_l}{a_l}$ for the individual coordinates. If $D\le M$ all factorial arguments are at most $2M$. If $D>M$ the normalization after~\eqref{resrow} leaves binomials with lower arguments at most $M$ and integer factors of bit length $O(\log(d+1))$. A common denominator for the binomial ratios is the product of the coordinate denominators over all single-coordinate choices. The remaining denominators involve only $O(M+1)$ factors per entry. Chain lengths are at most $M+1$. Clearing denominators and using fraction-free elimination at the indicated integer values thus takes polynomial bit cost in $B$ and the input length, by the usual minor bound for elimination.
\end{proof}

\paragraph{Why the extra rows matter.}
Take $m=(0,0,2,0)$, $P=(0,0,1,1)$, $Q=(1,1,0,0)$. For $i=1$, $j=2$ we have $\rho=1$ and $Z=\{0\}$. Choose the third coordinate as the distinguished coordinate. The only endpoint of degree one is $e_3$, and $0$ is also an endpoint, so no row of~\eqref{chainrow} remains. The two entries of~\eqref{resrow} are $0$ and $1/3$. The array therefore has rank one and WLP holds.

\paragraph{A middle test with cancellation.}
Take $m=(2,0,2,1)$, $P=(3,1,0,0)$ and compare $Q=(0,0,1,3)$ with $(0,0,2,2)$. The two choices of $m+Q$ differ by a permutation of exponents. Both Hilbert functions are $(1,4,9,15,19,19,15,9,4,1)$ by~\eqref{recur}. Here $i=4$, $j=5$, $\rho=2$. The columns and the endpoint tests can both be represented by $x_4,x_3$ modulo $L$. The $P$ contribution is zero. From~\eqref{kernel} the two $Q$ contributions in this order are
\[
 \frac1{10}\begin{pmatrix}6&-8\\-8&9\end{pmatrix},
 \qquad
 \frac1{10}\begin{pmatrix}1&-3\\-3&9\end{pmatrix}.
\]
All entries are nonzero in both arrays. Only the second algebra fails WLP. The second array shows why the pattern of zero entries cannot replace the arithmetic test.

\section{Arithmetic of the exponents}
\subsection{Fixed common part}
For $D\ge M+2$ the middle test is empty. At $D=M+1$ it has size one. For $D>M$ the strong tests cover all $0\le i\le M$. For each such $i$ we have $t<0$, $q=M-i$, and~\eqref{chainrow} is simply the square pencil
\begin{equation}\label{larged}
 \big(K_{m+P}(u,v)-\lambda K_{m+Q}(u,v)\big)_{u,v\in\mathcal D_i}
\end{equation}
after complementing its labels. Indeed $q<k$, and the two increments vanish in $T$.

\begin{theorem}\label{density}
Fix $m$ and two nonempty disjoint supports. For $D>M$, SLP is decided by nonvanishing of a polynomial in the increments and $D$ of degree at most $2(2M+1)B$, independent of the size of $D$. Among all ordered pairs of positive compositions of $D$ on these supports, the fraction failing SLP is $O(D^{-2})$ as $D\to\infty$. The exponent two is sharp.
\end{theorem}
\begin{proof}
In~\eqref{larged}, separately for $R=P,Q$, drop the scalar factor as above and clear denominators by multiplying by
\[
 \prod_l (m_l+R_l)^{\underline{m_l}}\prod_{a=0}^i(d-i-a).
\]
This multiplier is positive. Each entry becomes polynomial of degree at most $M+i$ in $R,D$, since the denominators indexed by a multi-index $a$ use $|a|$ falling factors, and the numerator binomials use at most that degree. The sum of squares of the $\lambda$-coefficients of the new determinant, multiplied over $i$, gives the asserted polynomial. We use $\sum_i H_i=B$.

For fixed $D$ each individual side determinant is a nonzero polynomial on its composition hyperplane. To see this, specialize that increment to $D e_l$ on any one allowed coordinate, admitting zeros just for this evaluation. If the compressed inverse kills some input, there is a degree-$i$ element $f$ in the enlarged box with $\pi_R f=0$ and $L^{d-2i} f$ divisible by $x_l^D$. Then $f=x_l^{m_l+1}f_0$. If $i<m_l+1$ this already gives $f=0$. Otherwise cancel $x_l^{m_l+1}$ and reduce modulo $x_l^{D-m_l-1}$, keeping the other bounds. This box has top degree $d-2(m_l+1)$, so multiplication by $L^{d-2i}$ is an isomorphism in the indicated complementary degrees. Thus $f$ is divisible by $x_l^D$, hence zero since $i<D$. This proves nonsingularity by injectivity of $I_R$.

For failure, the products of these individual determinants over $i$ must vanish on \emph{both} sides, by taking the constant and leading coefficients of~\eqref{larged}. On a support of size $r\ge2$ substitute $D$ minus the other parts for the last part. A nonzero polynomial of bounded degree vanishes on $O(D^{r-2})$ points of the resulting grid by the univariate root bound and induction. There are $\binom{D-1}{r-1}$ compositions, and the two choices are independent. A singleton has no exceptions. For sharpness, take $m=(1,1,0,0)$ with supports $\{1,3\},\{2,4\}$. Theorem~\ref{binary} below gives exactly one failing pair out of $(D-1)^2$ for every $D>2$.
\end{proof}

\subsection{A varying common part}
At $D=M+1$ the WLP test has size one. We turn this scalar into an explicit obstruction to any uniform description by polynomial inequalities. We use the Legendre polynomials $P_j(x)$ with $P_j(1)=1$.

\begin{theorem}\label{parity}
For an integer $a\ge1$ put
\[
\begin{aligned}
 m&=(a,a,a+1,1,0), & D&=3a+3, & Q&=(0,0,0,D-1,1),\\
 P&=(a+2,a+1,a,0,0),&&&\widetilde P&=(a+1,a+1,a+1,0,0).
\end{aligned}
\]
For $P$ the algebra has WLP precisely when $a$ is even. For every odd $a$, replacing $P$ by $\widetilde P$ restores WLP without changing the Hilbert function. No finite Boolean combination of polynomial inequalities in the exponents decides WLP, even with five variables and these fixed supports.
\end{theorem}
\begin{proof}
Here $d=2M+1$, $i=M$ and $\mathcal D_i=\{m\}$. By~\eqref{larged} WLP fails exactly when both individual scalars vanish. For integers $u,v\ge0$ set $l=\min(u,v)$ and define
\[
 J_l^{|u-v|}(2t-1)=
 \sum_{s=0}^l(-1)^s\frac{(u+v-s)!}{s!(u-s)!(v-s)!}\,t^{l-s}.
\]
In particular $J_l^0=P_l$ by Rodrigues' formula. On expanding~\eqref{kernel} and integrating powers of $t$, the scalar for $R$ vanishes precisely when
\[
 I(R)=\int_0^1 t^{D-1-\sum l_j}
       \prod_j J_{l_j}^{|m_j-R_j|}(2t-1)\,dt=0,\qquad l_j=\min(m_j,R_j).
\]
Indeed the denominators are $D-\sum s_j$, and the coefficients agree up to one nonzero factor independent of the $s_j$. We get $I(Q)=\int_0^1 t^{D-2}(Dt-(D-1))\,dt=0$.

Write $x=2t-1$, $N=a+1$, $U=P_a(x)$, $V=P_N(x)$, $\mu=N(N+1)$, and $\langle f\rangle=\frac12\int_{-1}^1 f(x)\,dx$. Comparing coefficients in the finite sums gives
\[
 J_a^1=\frac{U+V}{1+x},\qquad tJ_a^2=V+(1-x)V'/\mu .
\]
With $B_0=t(J_a^1)^2=(U+V)^2/(2(1+x))$ we obtain
\[
 I(P)=\langle(V+(1-x)V'/\mu)B_0\rangle,\qquad I(\widetilde P)=\langle VB_0\rangle .
\]
Use $-((1-x^2)V')'=\mu V$ and $(1-x)(U'+V')=N(U-V)$. Integration by parts gives
\begin{align*}
 \mu I(P)&=\langle V'((1-x^2)B_0'+(1-x)B_0)\rangle\\
 &=N\langle V'(U^2-V^2)\rangle
 =N(N-1/3)\langle U^3\rangle .
\end{align*}
For the last step substitute $V'=NU+xU'$ and integrate the two cubic derivatives. The boundary terms cancel since $V=xU$ at the endpoints. By parity $\langle P_j^3\rangle=0$ for odd $j$. For $j=2h$, the Legendre product formula~\cite[34.3.19 and 34.3.5]{DLMF} and orthogonality give
\[
 \langle P_{2h}^3\rangle=\frac{(2h)!^3}{(6h+1)!}\left(\frac{(3h)!}{h!^3}\right)^2>0 .
\]

If $a$ is odd then $N$ is even. Substituting $U=xV+(1-x^2)V'/N$ yields $B_0=(1+x)(V+(1-x)V'/N)^2/2$. Odd terms integrate to zero and $\langle(1-x^2)V(V')^2\rangle=\mu\langle V^3\rangle/2$ by the differential equation. Thus $I(\widetilde P)=(3N+1)\langle V^3\rangle/(4N)>0$. The first corners differ by permuting two exponents, so~\eqref{recur} gives equal Hilbert functions. Finally, along the first affine family every polynomial has eventually constant sign. A finite Boolean combination cannot alternate indefinitely.
\end{proof}

The obstruction concerns polynomial inequalities in the original exponents. It leaves room for tests using congruences, sums with variable limits or other arithmetic operations. In particular the scalar argument tests WLP only, since the smaller complementary degrees still have the pencils~\eqref{larged}.

\section{At most two shared variables}\label{sec:binary}
Call a variable private to one term if its exponent is positive there and zero in the other term. Count it toward that term's \emph{private degree} with its full exponent. The next theorem gives closed tests in the first case that permits failure.

\begin{theorem}\label{binary}
In characteristic zero assume at most two variables occur in both terms. A reduced term supported entirely on private variables implies SLP. In the remaining case with two shared variables, after exchanging the terms if needed, write
\begin{equation}\label{binaryform}
 F=X^vY^w(X^{D-\sigma}Z_0-cY^{D-\tau}T_0),\qquad v,w\ge1,
\end{equation}
where $Z_0,T_0$ are private monomials of degrees $\sigma,\tau<D$. If either private degree is zero, SLP holds. Otherwise, with $q_*=\lceil d/2\rceil-D$ and $\epsilon_*=1$ for even $d$, $0$ for odd $d$,
\[
\begin{array}{lll}
 \text{SLP fails}&\Longleftrightarrow&
 \sigma\le v,\quad \tau\le w,\quad \sigma+\tau<D,\\
 \text{WLP fails}&\Longleftrightarrow&
 q_*\ge0,\quad \sigma+q_*+\epsilon_*\le v,\quad \tau+q_*+\epsilon_*\le w.
\end{array}
\]
In the latter case the middle defect is one. Equivalently the WLP failure conditions are
\[
 D\le v+w+1,\qquad D+v-w>2\sigma,\qquad D+w-v>2\tau .
\]
\end{theorem}

\subsection{Private factors and signs}
We recall two facts about the sum $L$ on a box with top degree $r$. It splits the box into strings $b,Lb,\ldots,L^{r-2l}b$ with primitive $b$ of degree $l$ satisfying $\partial b=0$. Indeed $\partial L^a b=a(r-2l-a+1)L^{a-1}b$. With the positive inner product used above, orthogonal complements of strings are stable under both operators. Taking a vector of lowest remaining degree proves the decomposition. Moreover, over the reals,
\begin{equation}\label{hr}
 (-1)^l[b L^{r-2l}b]_{\rm top}>0\qquad (b\ne0).
\end{equation}
For completeness, $\exp(L)\exp(-\partial)\exp(L)$ takes $x^u$ to $(-1)^{|u|}u!x^{\gamma-u}/(\gamma-u)!$ in a box of corner $\gamma$. In one variable this follows from the binomial expansion, or by identifying $x^j$ with $\gamma^{\underline j}s^{\gamma-j}t^j$, so the two operators are $t\partial_s,s\partial_t$ and the substitution is $(s,t)\mapsto(t,-s)$. Tensor the one-variable formulas. On the string starting at $b$ the same operator takes $b$ to $L^{r-2l}b/(r-2l)!$ by the displayed lowering relation. Comparing proves~\eqref{hr}. Distinct starting degrees pair orthogonally in complementary degrees since raising the later primitive too far kills it.

A private block of degree $\sigma>0$ in $E_P$ may be replaced by one variable $z$ of exponent $\sigma$ without changing any of the tested kernel dimensions. Indeed, in its decomposition only the string from $1$ to $L_{\rm priv}^{\sigma}$ meets the bottom or top private degree. The remaining strings vanish under $\pi_P$ and miss $I_P T$. By Lemma~\ref{fib} they give direct summands, tensored with the other variables of the box. Each such tensor is a sum of strings centered at $d/2$ by applying the box decomposition to pairs of strings, so contributes no kernel in a test. On the longest string the top monomial is a nonzero multiple of $L_{\rm priv}^{\sigma}$, absorbed by rescaling $\lambda$. The same applies on the second side. Thus an entirely private increment gives the singleton case of Section~\ref{sec:slp}. Disjoint supports now force~\eqref{binaryform} whenever neither increment is entirely private and at most two variables are shared.

Suppose $\sigma,\tau>0$ and write $a=D-\sigma$, $b=D-\tau$, $L'=x+y$ and
\[
 T=K[x,y]/(x^{v+1},y^{w+1}),\qquad
 A'=T((v+a,w)),\qquad B'=T((v,w+b)).
\]
In the last two expressions $T(\,\cdot\,)$ denotes the box construction. For either test in Theorem~\ref{criterion}, we claim that the desired kernel is
\begin{equation}\label{simul}
 \{f\in T_q:x^af\in (L')^k A'_{i-\sigma},\quad
 y^bf\in (L')^k B'_{i-\tau}\}\big/(L')^k T_t .
\end{equation}
Here $U$ in Lemma~\ref{fib} is zero as both terms have a private factor.

In the even middle test the first condition of~\eqref{obs} on the first side asks whether $z^\sigma x^af$ vanishes modulo $L'+z$. Setting $z=-L'$ gives $(L')^\sigma x^af\in (L')^{\sigma+1}A'$. Since $(L')^\sigma$ is an isomorphism from degree $j-\sigma$ to $j$ in $A'$, this is exactly the first divisibility in~\eqref{simul}. A preimage divisible by $z^\sigma$ then works and projects to zero. The second side is identical.

In a complementary test consider the real symmetric form on $T_q$ given by
$\pi_P L^{-k} I_P$ paired against $T_q$ by complementation. Its value at $f,f$ is $[I_P f\cdot L^{-k} I_P f]_{\rm top}$. We show that after multiplication by $(-1)^i$ this form is positive semidefinite with kernel the first condition of~\eqref{simul}. In $A'$ of top degree $r=d-\sigma$, expand $x^af$ in primitive strings. In a contributing string starting at degree $l$ put $s=i-l$, $N=r-2l$. Its component is $(L')^{N-s}b_l$ with $0\le s\le N$. In its tensor with $K[z]/z^{\sigma+1}$, order the source by private exponents $0,\ldots,h$ and the target by $\sigma,\ldots,\sigma-h$, with $h=\min(s,\sigma)$. The matrix of $L^k$ is
\[
 T_{uv}=\binom{k}{\sigma-u-v},\qquad 0\le u,v\le h .
\]
Only the upper left entry of its inverse contributes to the pairing. It vanishes if $s\ge\sigma$ and has sign $(-1)^s$ otherwise. Indeed reversing the columns in the determinant and the corresponding cofactor gives binomial matrices $\binom{k}{m-u+v}$ with $m=\sigma-h$ and $m=\sigma-h-1$, respectively. Such determinants are positive for $0\le m\le k$ by the nonintersecting path formula, using $k$ east or northeast steps from successive heights to the same heights shifted by $m$. Taking identical steps gives a disjoint family. Here $m=\sigma-h\le k$ since $k=N+\sigma-2s$. When $\sigma-h=0$ the cofactor has positive size, negative shift and zero determinant. The reversal signs give the assertion.

By~\eqref{hr} the nonzero contributions all have sign $(-1)^{s+l}=(-1)^i$. The omitted components $s\ge\sigma$ are exactly the image of $(L')^k$ from degree $i-\sigma$. Applying this also to the second side and specializing $\lambda=-1$ shows that the generic kernel is the intersection of these two kernels. The intersection is always contained in the kernel, and at this specialization equality holds by semidefiniteness. This proves~\eqref{simul}.

\subsection{Evaluating the intersection}
Assume $q\ge0$. Write $f=\sum_c f_c x^cy^{q-c}$, where $(q-w)_+\le c\le\min(q,v)$ and $u_+=\max(u,0)$. Let $N=H_q$ be the number of these consecutive nodes. Set
\[
 l=\min(a,(w-q)_+),\quad l'=\min(b,(v-q)_+),\qquad A_1=a-l,\quad B_1=b-l'.
\]
Under the normalization $f_c/\binom qc$, the two conditions of~\eqref{simul} specify evaluation spaces of rational functions
\begin{equation}\label{fractions}
 \frac{p(c)}{\prod_{j=l+1}^a(c+j)},\quad \deg p\le t+A_1,
 \qquad
 \frac{p'(c)}{\prod_{j=l'+1}^b(q-c+j)},\quad \deg p'\le t+B_1 ,
\end{equation}
where $p'$ denotes a second polynomial. A negative bound gives the zero space.

Indeed take all degree-$(t+a)$ source monomials in the first box, including those giving zero columns. After dividing the target row $c+a$ by $\binom{q+a}{c+a}$ the columns for $(L')^k$ are proportional to
$(c+a)^{\underline s}(q-c)^{\underline{t+a-s}}$ for $0\le s\le t+a$. They form a polynomial basis before evaluation by triangularity at $c+a=0,\ldots,t+a$. The extra rows $c=-l,\ldots,-1$ must vanish. Removing these factors and changing the normalization to $\binom qc$ gives the first expression. Exchanging variables gives the second.

Write $d_1=\min(N,(t+A_1+1)_+)$, $d_2=\min(N,(t+B_1+1)_+)$ and $O=\min(N,(t+1)_+)$. The two spaces have dimensions $d_1,d_2$ and their intersection has dimension
\begin{equation}\label{inter}
 \max(O,d_1+d_2-N).
\end{equation}
If $t\ge-1$ the denominators are coprime, so before evaluation the intersection consists of polynomials of degree at most $t$. By dimension their sum contains all numerators of degree at most $t+A_1+B_1$ over the product denominator. Evaluation at distinct nodes proves~\eqref{inter}.

For $t<-1$ put $r=-t$. A basis before evaluation on the left is
\[
 \frac1{(c+u)(c+u+1)\cdots(c+u+r-1)}
   =\frac1{(r-1)!}\int_0^1 x^{c+u-1}(1-x)^{r-1}\,dx,
 \qquad l+1\le u\le a-r+1 .
\]
The first poles give independence successively. On the right use the analogous basis in $q-c$ and invert the integration variable. The integrands become $x^c x^{-q-u-1}(1-x^{-1})^{r-1}$ on $(1,\infty)$, up to the same scalar.

Choose $m_0=\min(N,d_1+d_2)$ columns in consecutive blocks from the two lists, reversing the second block. Take the first $m_0$ rows. By multilinearity their determinant is an integral of a determinant of consecutive powers of the integration nodes. Order the nodes separately within each of the two intervals and sum over their permutations. This gives the Vandermonde on all nodes times a Vandermonde within each block, with positive monomial factors and weights. Indeed the powers from the column weights are consecutive and increasing within each block after the reversal. All integrals converge since $0\le c\le q$. The ordered integrand is positive, giving maximal rank for the sum and proving~\eqref{inter}.

\begin{proof}[Conclusion of Theorem~\ref{binary}]
Since $t<q$ and $t+q\le v+w$, the subspace divided out in~\eqref{simul} has dimension $H_t=O$. The resulting defect is
\begin{equation}\label{binarydef}
 \boxed{\displaystyle
 \left[\min(q+1,v-\sigma-\epsilon+1,w-\tau-\epsilon+1,
                   i-\sigma-\tau-\epsilon+1)-(i-D+1)_+\right]_+ .}
\end{equation}
To see the simplification of $(d_1+d_2-N-O)_+$, put $R=(t+1)_+$ and $n_0=N-R$. If $n_0\le0$ the defect is zero. Otherwise $d_1-R=\min(n_0,u_+)$ with $u=\min(v-\epsilon,i)+1-\sigma-R$, and $d_2-R$ is analogous with $u'$ using $w,\tau$. The defect becomes $[\min(n_0,u,u',u+u'-n_0)]_+$. For $z=i+\epsilon=v+w-q$, the identity $\min(v,z)+\min(w,z)=z+N-1$ follows from $N=\min(q+1,v+1,w+1,z+1)$. Hence $u+u'-n_0=i-\sigma-\tau-\epsilon+1-R$. This gives~\eqref{binarydef}, also zero if $n_0\le0$ or $q<0$.

For $\epsilon=0$ a positive defect requires $v\ge\sigma$, $w\ge\tau$ and $D>\sigma+\tau$. Under these conditions $i=\sigma+\tau$ is a valid complementary test with defect one. In the middle test $q=q_*$, $t=q-1$. For $q\ge0$ the second and third terms of the minimum must exceed $q$, and adding these two inequalities makes the fourth automatic. Separating the two parities of $d$ gives the stated linear inequalities. This proves both criteria.
\end{proof}

\section{Two powers and a square-zero ideal}\label{sec:pair}
We now prove Theorem~\ref{main}(3), using local notation for the boxes and their sizes. In dual variables $X,Y,Z,T,U_1,\ldots,U_h$, let $G,H$ be monomials of degree $d-k$ in which both $Z,T$ have exponent $k-1$, where $k\ge1$. Set
\[
 F=Z^kG-cT^kH,\qquad J=(z^k,t^k)\subset A_F,\qquad B=A_F/J.
\]
The \emph{box} of a monomial consists of all divisors, including $1$. The algebra of the box has the corresponding differential monomials as a basis, with products outside it set to zero.

\begin{lemma}\label{pair}
The algebra $B$ is the monomial quotient with basis the union of the boxes of $G,H$. One has $J^2=0$ and a perfect pairing $J_i\times B_{d-i}\to K$. In particular, with $b_i=\dim_K B_i$,
\begin{equation}\label{sum}
 h_i=b_i+b_{d-i}.
\end{equation}
For $i<j$, multiplication by any element of $A_{j-i}$ from $A_i$ to $A_j$ has rank at most
\begin{equation}\label{rank}
 b_i+b_{d-j}.
\end{equation}
Equality holds if multiplication by this element on $B$ is injective both from $i$ to $j$ and from $d-j$ to $d-i$.
\end{lemma}
\begin{proof}
Operators with both $z,t$ exponents below $k$ give contractions supported where exactly one of $Z,T$ has exponent at least $k$. The two regions identify the contributing term, and within either term distinct operators have distinct outputs. Such an operator survives precisely when it divides $G$ or $H$ in exponent notation. Operators in $J$ give contractions supported where both exponents are below $k$. They span exactly the dual monomials dividing $G$ or $H$, since $z^k,t^k$ isolate the two terms. This proves the description of $B$ and $\dim J_i=b_{d-i}$. All three products of the two generators kill $F$. The perfect pairing on $A$ by contraction in total degree $d$ therefore pairs $J_i$ perfectly with $B_{d-i}$.

The image modulo $J_j$ has dimension at most $b_i$ and the part in $J_j$ at most $b_{d-j}$. Under the two injectivity hypotheses the first bound is attained, and the restriction to $J_i$ surjects onto $J_j$ by duality. No algebra splitting is required.
\end{proof}

\begin{corollary}\label{spec}
For all $n\ge4$ and any field in divided powers, the middle map for
\[
 F=XYU_1\cdots U_{n-4}(X^{n-2}Z-cY^{n-2}T)
\]
has generic corank exactly one. In particular WLP fails, as predicted in~\cite[Example 3.7]{ADF} from computations for $4\le n\le10$.
\end{corollary}
\begin{proof}
Here $d=2n-3$ and $k=1$. The quotient $B$ is the tensor product of
$C=K[x,y]/(x^n,y^n,x^2y^2)$ and $K[u_1,\ldots,u_{n-4}]/(u_1^2,\ldots,u_{n-4}^2)$. In $C$, degree two has dimension three and degrees $3,\ldots,n-1$ have dimension four. Multiplication by $x+y$ is injective from each degree $2,\ldots,n-2$ to the next. Indeed through degree $n-1$ the pure-power relations do not intervene and $x+y$ is coprime to $x^2y^2$. Splitting by squarefree monomials gives injectivity on $B$ from $n-2$ to $n-1$. Only the top squarefree monomial contributes an increase in dimension, so $b_{n-1}-b_{n-2}=1$. Now apply~\eqref{sum} and~\eqref{rank}.
\end{proof}

\subsection{Prescribing the plateau}
Let $h=n-4$. Fix disjoint sets $E,L\subseteq\{1,\ldots,h\}$ of sizes $p=r-2$ and $q=s-2$. For positive integers $k,w,b$ choose $u$ subject to the following conditions.
\begin{equation}\label{parameters}
 R=2(k-1)+hw,\qquad W=k^2(w+1)^h,\qquad
 u\ge b+2R+k+\max(p,q),\qquad d=4u-b+3 .
\end{equation}
Use the monomials
\begin{equation}\label{construction}
\begin{aligned}
 g&=X^uY^uZ^{k-1}T^{k-1}\prod_{i=1}^h U_i^w,\qquad e=d-k-2u-R,\\
 G&=gX^{e-p}\prod_{i\in E}U_i,\qquad
 H=gY^{e-q}\prod_{i\in L}U_i,\qquad F=Z^kG-cT^kH .
\end{aligned}
\end{equation}
The large exponents $u+e-p,u+e-q$ are at least $2u+R+3$. Thus the support sizes after cancellation are $r,s$. Every variable occurs, and the first contractions are independent since the two monomials have no common divisor of degree $d-1$. Put
\[
 M_G=(u+1)k^2(w+2)^p(w+1)^{h-p},\qquad
 M_H=(u+1)k^2(w+2)^q(w+1)^{h-q},\qquad M=M_G+M_H.
\]

\begin{theorem}\label{scale}
Over every field the algebra in~\eqref{construction} has its maximum exactly on
$[\alpha,\beta]=[2u-b+2,2u+1]$. Its invariants are
\begin{equation}\label{values}
 N=b,\qquad S=2M-(R+b-1)W,\qquad
 \Dil(A)=\Rees(A)=2M ,
\end{equation}
where $\Rees(A)=\min_{a\in\m}\dim_K A/aA$. For $\alpha\le i<j\le\beta$, the largest rank of multiplication by an element of $A_{j-i}$ from $A_i$ to $A_j$ is
\begin{equation}\label{loss}
 S-(j-i)W.
\end{equation}
All these ranks are attained by powers of $x+y$. In particular $\delta(A)=W$ if $b\ge2$, and $\delta(A)=W-1$ if $b=1$.
\end{theorem}
\begin{proof}
For a monomial $V$ let $C_i(V)$ count its degree-$i$ divisors. By Lemma~\ref{pair},
\begin{equation}\label{union}
 b_i=C_i(G)+C_i(H)-C_i(g).
\end{equation}
The first two counts attain their respective maxima $M_G,M_H$ throughout
\[
 [u+R+\max(p,q),\,2u+R+3].
\]
For $G$, every choice of the exponents other than that of $X$ has a unique completion in this range. For $H$ use $Y$. Multiplication by $x+y$ between consecutive degrees in the range is an isomorphism on each of these two box algebras. In the indicated bases the matrices are triangular with diagonal one, upon ordering by the exponent of the other variable. The natural map from $B$ to the direct sum of the two algebras is injective by the monomial bases. Thus all powers of $x+y$ between degrees in this range act injectively on $B$.

Let $V_0$ denote the box of the factor $g/(X^uY^u)$, written in differential variables. It has $W$ elements with mean degree $R/2$ by complementation. For $i\ge u+R$ the two-variable count gives
\begin{equation}\label{tail}
 C_i(g)=\sum_{v\in V_0}(\beta-i+|v|)_+,\qquad a_+=\max(a,0),
\end{equation}
where $|v|$ denotes degree. In particular $b_i=M-W(\beta-i+R/2)$ on $[\alpha,\beta]$. This interval is invariant under $i\mapsto d-i$. Formula~\eqref{sum} gives the stated value of $S$ there. One step beyond $\beta$, only $v=1$ changes the linear extrapolation in~\eqref{tail}, by one. Hence $h_{\alpha-1}=h_{\beta+1}=S-1$. All degrees just used lie in the common range above. Unimodality, proved independently in Section~\ref{sec:shape}, now gives the exact maximum interval. Equations~\eqref{rank} and~\eqref{sum} give~\eqref{loss}. When $b=1$, one has $b_\alpha-b_{\alpha-1}=W$ and $b_{\alpha+1}-b_\alpha=W-1$. The map entering the maximum therefore has kernel of dimension $W-1$ for $\ell=x+y$, the smallest possible.

It remains to count generators. For every ideal $I$ and $a\in\m$,
\[
 \dim I/\m I\le\dim I/aI=\dim\ker(a|_I)\le\dim\ker(a|_A)=\dim A/aA .
\]
For $a=x+y$ this last dimension is at most twice the total kernel dimension on $B$, by the exact sequence with submodule $J$ and the duality of Lemma~\ref{pair}. The embedding of $B$ into the two box algebras bounds its kernel dimension by $M$. Indeed, setting $y=-x$ in the box of $G$ leaves the bound $x^{u+1}=0$ and the other bounds unchanged, giving dimension $M_G$. The other box contributes $M_H$.

Conversely take $a_0=2u+R+1=\deg g+1$. Then $b_{a_0}=M$ and $d-a_0\le a_0$. In the equality case $R=0$, $b=1$ and $S=2M$, so $\m^{a_0}$ attains the bound. Otherwise $d-a_0<a_0$. The ideal generated by $J_{d-a_0}$ and $A_{a_0}$ needs at least $M$ generators in its first degree by duality. In degree $a_0$ all multiples of the earlier generators lie in $J$, leaving at least $b_{a_0}=M$ more generators. This attains the upper bound.
\end{proof}

\paragraph{Two examples in four variables.}
Take $k=2$ and $c=1$. For $(u,b)=(7,1)$ the dual generator is $X^{19}Y^7 Z^3T-X^7Y^{19}ZT^3$. Dimensions $119,120,119$ occur in degrees $14,15,16$. The largest rank into the unique peak is $116$ and $\Dil(A)=128$. For $(u,b)=(10,4)$ the dual generator is $X^{25}Y^{10}Z^3T-X^{10}Y^{25}ZT^3$. Its four peak degrees $18$ through $21$ have dimension $156$. The best ranks across one, two and three steps there are $152,148,144$, respectively, and $\Dil(A)=176$.

\subsection{The same Hilbert function with strong Lefschetz}
We show explicitly why even the full Hilbert function cannot detect the preceding defects. A symmetric sequence is an SI-sequence if its first differences through the middle, taking $h_{-1}=0$, form the Hilbert function of a standard graded algebra.

\begin{proposition}\label{si}
Every Hilbert function in Theorem~\ref{scale} is an SI-sequence. In characteristic zero it occurs for a standard graded Artinian Gorenstein algebra $A'$ with SLP and $\Dil(A')=S$.
\end{proposition}
\begin{proof}
Let $V_G,V_H$ be the boxes of the factors of $G,H$ in the variables other than $X,Y$, written again in differential variables. Their intersection is $V_0$. Form the following finite set of monomials, where $a$ ranges over nonnegative integers.
\begin{equation}\label{order}
\begin{array}{lll}
 x^av &v\in V_0 &a\le\alpha-2|v|,\\
 x^av &v\in(V_G\cup V_H)\setminus V_0 &a\le u,\\
 z^kx^av &v\in V_G &a\le u,\\
 t^kx^av &v\in V_H &a\le u .
\end{array}
\end{equation}
The rows are disjoint. Since $\alpha-2R\ge u$ and both $z,t$ exponents in the boxes are less than $k$, division by any variable that occurs stays in the set. This includes the transitions from the last two rows to the first two. The largest degree is $\alpha$, since $u+k+R+\max(p,q)\le\alpha$.

We verify its counts. In the first half, symmetry of the degree-$(d-k)$ boxes gives
\[
 h_i=b_i+C_{i-k}(G)+C_{i-k}(H)-C_{d-i}(g)
\]
with negative indices interpreted as zero. For fixed $v\in V_G$, the count of $Y$-exponents at degree $i-k$ is $\max(0,1+\min(u,i-k-|v|))$, since the $X$ bound is inactive. Thus the first differences of the shifted $G$ count are exactly the third row. The fourth row is obtained in the same way.

In $b_i$ each $v$ outside the intersection gives the second row. For $v\in V_0$, put $j=i-|v|$. Until the middle, $j\le2u+1$. The union of the two rectangles has $j+1$ choices for $j\ge0$, since at least one of the two exponents is at most $u$. Its first difference contributes one starting at $i=|v|$. By~\eqref{tail} the last subtracted term contributes $(i-\alpha+|v|)_+$ before taking differences. Thus the contribution one ends at $i=\alpha-|v|$, giving exactly the first row. This proves the SI assertion by taking the quotient by all monomials outside~\eqref{order}.

Altafi's realization theorem~\cite[Theorem 3.2]{Altafi} gives $A'$ with SLP. A weak Lefschetz element on this unimodal sequence has quotient of total dimension $S$ by summing positive differences. The generator bound in the preceding proof gives $\Dil(A')=S$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}(3)]
For each sufficiently large $d$, take $u=\lfloor2d/7\rfloor$, $b=4u+3-d$ and $k=w=\lfloor u/(10(h+3))\rfloor$. Then $b/u\to1/2$ and $2R+k\le(2h+5)u/(10(h+3))$, so~\eqref{parameters} holds eventually. Now $W=\Theta(d^{n-2})$ and $R+b-1=\Theta(d)$. Apply Theorem~\ref{scale} and Proposition~\ref{si}. Alternatively, any fixed $b$, including one, works along $d=4u-b+3$ as $u$ grows with the same $k,w$.

For optimality, quotienting any standard graded algebra of embedding dimension $n$ by a nonzero linear form leaves at most $n-1$ variables. The cokernel in degree $j+1$ thus has dimension at most $\binom{j+n-1}{n-2}$. The total quotient dimension is at most $\binom{d+n-1}{n-1}$ by summation. The rank shortfall is at most the cokernel dimension even without unimodality, and $\Dil$ is bounded by the total quotient dimension as proved above.
\end{proof}

\begin{corollary}\label{log}
In every fixed embedding dimension $n\ge4$, both orders in Theorem~\ref{main}(3) occur simultaneously with a log-concave Hilbert function.
\end{corollary}
\begin{proof}
Take $p=q=0$ in~\eqref{construction}. Write $L_j(t)=1+t+\cdots+t^{j-1}$. Up to degree $u$, the first differences in~\eqref{order} count all strings of monomials in $x$ which have started by the given degree, since none have yet ended before that degree. Thus $h_0,\ldots,h_u$ are the first $u+1$ terms of the twice iterated partial sums of the coefficients of
\[
 L_{w+1}(t)^h L_k(t)^2(1+2t^k).
\]
The coefficients of $L_k(t)^2(1+2t^k)$ are $j+1$ for $0\le j\le 2k-1$ and $2(3k-1-j)$ for $2k\le j\le3k-2$. This sequence is log-concave. Convolution preserves log-concavity for nonnegative sequences with interval support. Indeed the lower triangular Toeplitz matrices have nonnegative minors of order two by the ratio test, and multiplication preserves this by Cauchy--Binet. This also covers taking partial sums. Hence the prefix is log-concave. All strings have started by degree $u$, so the first differences are nonincreasing from index $u$ through the middle. This gives concavity there, hence log-concavity, and symmetry handles the center and the other half.
\end{proof}

\section{The shape of every binomial Hilbert function}\label{sec:shape}
We return to~\eqref{form}. The two terms may now have arbitrarily large common part. Write $H_F(t)=\sum_i h_i t^i$, with the series of the zero form defined to be zero. For a positive length vector $L$ put
$B_L(t)=\prod_i(1+t+\cdots+t^{L_i-1})$. This is the Hilbert series of the box with corner $L-\one$.

\begin{lemma}\label{rec}
With $L=m+\one$ and $F'=x^{P+Q}\circ F$, one has
\begin{equation}\label{recur}
 H_F=B_{L+P}+B_{L+Q}-(1+t^D)B_L+t^D H_{F'} .
\end{equation}
A surviving single monomial in $F'$ contributes its full box.
\end{lemma}
\begin{proof}
Let $R=K[x_1,\ldots,x_n]/(x_i^{L_i+P_i+Q_i}:1\le i\le n)$ and put $e=cx^P$, $f=x^Q$. Applying $f-e$ to the top dual monomial of $R$ gives $F$. Thus $h_i$ is the rank of multiplication by $f-e$ on $R_i$. Write $U,V$ for the kernels of multiplication by $e,f$ in $R$. Disjoint supports and the monomial basis give $eR\cap fR=efR$ and $\ker(ef)=U+V$.

On the degree-$i$ kernel of $e-f$ send $w$ to $ew=fw$. The kernel of this map is $(U\cap V)_i$, and the image is the entire kernel of $e-f$ on $(efR)_{i+D}$. Indeed, write a proposed image as $efv$. Its being killed by $e-f$ says $(e-f)v\in U+V$. This is exactly the compatibility condition for
\[
 w\equiv fv\pmod U,\qquad w\equiv ev\pmod V .
\]
A solution can be taken homogeneous of degree $i$.

The quotient by $U\cap V$ has series $B_{L+P}+B_{L+Q}-B_L$ by inclusion-exclusion. The module $efR$ is $R/(U+V)$ shifted up by $2D$. The latter quotient has top dual monomial $X^{[m]}$, on which $f-e$ gives $F'$. Hence the dimension to subtract in degree $i$ is the degree-$(i-D)$ coefficient of $B_L-H_{F'}$. This proves~\eqref{recur}.
\end{proof}

When $F'=0$ this recovers the connected-sum count of~\cite[Proposition 3.3]{ADF}. For general $F$, iteration alone leaves alternating terms that obscure the shape. We next express the answer as a positive sum of centered products.

\subsection{Moving exponents}
Use the Laurent polynomials
\[
 [a]=z^{1-a}+z^{3-a}+\cdots+z^{a-1},\qquad
 C_L=\prod_i[L_i],\qquad \HH_F=z^{-d}H_F(z^2).
\]
Centering~\eqref{recur} leaves $\HH_{F'}$ unchanged when $F'\ne0$, as its degree before centering is $d-2D$. The other terms become
\[
 C_{L+P}+C_{L+Q}-(z^D+z^{-D})C_L.
\]
Choose $i$ maximizing $L_i+P_i$ on $\supp P$, and $j$ maximizing $L_j+Q_j$ on $\supp Q$. In $L+P$ move the increments $P_k$ for $k\ne i$ in $\supp P$ to position $i$, one at a time. With $u,v$ the current lengths at $i,k$ and $a=P_k$, we have $u\ge v>a>0$ and
\begin{equation}\label{move}
 [u][v]-[u+a][v-a]=[a][u-v+a].
\end{equation}
At each move record a copy of the current vector with those two lengths replaced by $a,u-v+a$. Then update $u,v$ to $u+a,v-a$. Do the same independently for $L+Q$ with target $j$. After the moves use
\begin{equation}\label{merge}
 [a+D][b]+[a][b+D]-(z^D+z^{-D})[a][b]=[D][a+b]
\end{equation}
to record one more vector, namely $L$ with $L_i,L_j$ replaced by $D,L_i+L_j$. Both identities follow by multiplying through by $(z-z^{-1})^2$.

Continue with $F'$ if it is a binomial, record its length vector if it is a single monomial and stop at zero. Equivalently, the successive binomial steps use $L=m+\one-a(P+Q)$ for consecutive integers $a\ge0$ as long as $L$ is positive in every coordinate. At the first invalid $L$, record whichever of $L+P,L+Q$ is positive in every coordinate, if either. Disjointness precludes both. For the resulting multiset $\B$ the construction proves
\begin{equation}\label{pos}
 \boxed{\displaystyle \HH_F=\sum_{B\in\B} C_B .}
\end{equation}
For the initial binomial step, the vector from~\eqref{merge} has box degree $d$, whereas a move at $k$ gives degree $d-2L_k$ by~\eqref{move}. Each subsequent step lowers the current degree by $2D$. In particular all box degrees are at most $d$ and have its parity.

\subsection{Peak formulas and strict increase}
Put $s_B=\sum_i(B_i-1)$, $M_B=\max_i(B_i-1)$ and
$\rho_B=\max(s_B\bmod 2,2M_B-s_B)$. With upper entries below $n-1$ interpreted as giving zero, the formulas are
\begin{equation}\label{peaks}
 \boxed{\begin{aligned}
 N&=1+\min_{B\in\B}\rho_B,\\
 S&=\sum_{B\in\B}\ \sum_{T\subseteq\{1,\ldots,n\}}(-1)^{|T|}
 \binom{\lfloor s_B/2\rfloor-\sum_{j\in T}B_j+n-1}{n-1}.
 \end{aligned}}
\end{equation}

\begin{proof}[Proof of Theorem~\ref{main}(1)]
The identity $[u][v]=\sum_{a=0}^{\min(u,v)-1}[u+v-1-2a]$ decomposes every $C_B$ into centered strings $[r+1]$. The occurring $r$ are exactly
$\rho_B,\rho_B+2,\ldots,s_B$. Indeed this holds for one factor. Adding a factor $[t+1]$ replaces each $r$ by the range from $|r-t|$ to $r+t$ in steps of two. Consecutive ranges overlap or are adjacent in this parity. The smallest distance of $t$ from the old range, with old total $s$ and maximum $M$, is $\max((s+t)\bmod2,2M-s-t,t-s)$, as required.

The strings are nested, so their sum is symmetric and unimodal and its maximum interval is the shortest string. The central coefficient of a box counts bounded compositions of $\lfloor s_B/2\rfloor$. Inclusion-exclusion gives~\eqref{peaks}.

It remains to exclude equal adjacent values below the maximum. On the first half, including index zero, the positive first differences of a single box occupy a consecutive interval starting at $(d-s_B)/2$, since the string lengths have no gaps in their parity. For the box from the initial~\eqref{merge} this interval is $[0,g_0]$, where
\[
 g_0=\min(\lfloor d/2\rfloor,d-M),\qquad
 M=\max\big(\{D-1,m_i+m_j+1\}\cup\{m_l:l\ne i,j\}\big).
\]
For an initial move at $k$, the interval starts at $m_k+1\le\lfloor d/2\rfloor$ since its box degree is nonnegative. Also $m_k\le d-M$. Indeed $m_k$ is itself one of the exponents of the box from~\eqref{merge}. If it is the largest, use $2(m_k+1)\le d$, and otherwise sum the other exponents. Thus the new interval starts by $g_0+1$.

If $F'\ne0$, then $|m|\ge D$, so $D\le\lfloor d/2\rfloor$ and $M\le |m|+1$. Consequently $D\le g_0+1$. By induction on degree the positive first differences of this shifted remainder occupy a single interval starting at $D$, also when it is a monomial. The union of all these intervals is consecutive, and the differences are nonnegative throughout the first half. This proves strict increase up to the maximum, and symmetry finishes the proof.
\end{proof}

\paragraph{Example and evaluation.}
For $m=(0,3,2)$, $P=(1,1,0)$, $Q=(0,0,2)$ the three recorded vectors, up to reordering their entries, are $(1,4,3),(1,2,7),(1,4,1)$. The last is a surviving monomial. The sequence is $(1,3,5,6,6,5,3,1)$.

Log-concavity in Corollary~\ref{log} is an extra condition. For $X^{17}Y^{17}Z^{17}-X^{36}Y^5Z^5T^5$ the entries at $15,16,17$ are $316,333,351$ by~\eqref{recur}, using just the first three boxes since $D=24$. Here $333^2<316\cdot351$.

The degree need not govern the number of iterations. Fix tie breaking and the order of moves by coordinate index. For each target pair, its valid step indices $a$ form an integer interval cut out by linear inequalities. Within this interval every recorded length for a fixed move is affine in $a$. The parity of $s_B$ is fixed, so $\rho_B$ is a maximum of affine functions. It suffices to check endpoints and the neighboring integers of pairwise intersections in the interval. This computes $N$ in polynomial time in the binary input size. For $S$ each inclusion-exclusion summand is polynomial of degree at most $n-1$ on its nonzero interval. Expanding in the basis $\binom{a-a_0}{j}$ at the left endpoint $a_0$ by finite differences of its polynomial extension and summing by the hockey-stick identity avoids a loop over the degrees, at the cost of a subset sum. For binary input size $l$ the resulting time is $2^n\operatorname{poly}(l)$, since each degree-$(n-1)$ polynomial needs at most $n$ evaluations and all lengths, binomial coefficients and intermediate sums have polynomial bit size.

\section{A singleton support guarantees strong Lefschetz}\label{sec:slp}
A positive formula for dimensions alone cannot give Lefschetz maps, as Section~\ref{sec:pair} illustrates. When one reduced term is a pure power we can instead realize centered boxes as successive module quotients in a degeneration.

\begin{proof}[Proof of Theorem~\ref{main}(2)]
Assume characteristic zero. If necessary multiply $F$ by $-c^{-1}$ and exchange the terms so that $P$ has singleton support. In the ring of Lemma~\ref{rec}, rename the variables so that
\[
 R=K[x,y_1,\ldots,y_{n-1}]/(x^a,y_1^{b_1},\ldots,y_{n-1}^{b_{n-1}}),
 \qquad e=cx^D,\qquad f=y^Q ,
\]
where $a>D$, $b_j>Q_j$, $\sum Q_j=D$. Here $Q$ omits its zero $x$-coordinate and may have other zero coordinates. Set
\[
 C=a-D,\qquad q=\lceil a/D\rceil,\qquad B=(q-1)D,\qquad T=\sum_j(b_j-1).
\]
Then $B-D<C\le B<a$ and $d=C-1+T$.

The algebra $A$ is $R/\ker(e-f)$, where the kernel is for multiplication. Take the highest $x$-power as initial part. The initial ideal in $R$ is spanned by the monomials
\begin{equation}\label{initial}
 x^iy^\nu\quad\text{with}\quad i\ge C,\qquad f^{\lfloor i/D\rfloor+1}y^\nu=0\ \text{in }R .
\end{equation}
Indeed a kernel vector $\sum_{i=0}^{a-1} x^i w_i(y)$ satisfies $fw_i=cw_{i-D}$ with negative indices zero. Its highest index $i$ must satisfy $i+D\ge a$, and iteration gives the second condition termwise since nonzero monomial images are distinct. Conversely, for such a monomial choose the coefficients $w_{i-jD}=c^{-j}f^jy^\nu$ down to the last nonnegative index and set all others to zero. This completes it to a kernel vector.

By~\eqref{initial}, the standard monomials in the initial quotient form at most three boxes. Omit an empty interval or any row with a nonpositive length.
\[
\begin{array}{c|c|c}
 \text{range of }i & \text{lengths in } y & \text{sum of extreme degrees}\\ \hline
 [0,C)& b & C-1+T\\
 {}[C,B)& b-(q-1)Q & C+B-1+T-(q-1)D\\
 {}[B,a)& b-qQ & B+a-1+T-qD
\end{array}
\]
The last column is identically $d$. The spans of monomials starting at the indicated thresholds and continuing to the end are submodules. Their successive quotients are shifted monomial complete intersections, one for each row.

By the Stanley--Watanabe theorem in characteristic zero (see~\cite[Theorem 1.1 and Proposition 2.3]{Cook}), the form $\ell=x+\sum y_j$ is strong Lefschetz on each box. Since all boxes have center $d/2$, each power $\ell^{d-2i}$ gives an isomorphism in degrees $i,d-i$ on every successive quotient for $i\le d/2$. The filtered map is therefore an isomorphism on the initial quotient.

For clarity, apply $x\mapsto t^{-1}x$ for $t\ne0$ to the completed kernel vectors above and multiply each by $t^i$ for its leading index $i$. This gives vectors polynomial in $t$ with distinct leading monomials and all lower terms divisible by $t$. In each degree they form, together with the standard monomials, a unit triangular basis even at zero. They span the transformed kernel for $t\ne0$ and the initial ideal at zero. Reduction in this basis gives complementary multiplication matrices polynomial in $t$. Their determinants are nonzero at zero. The field is infinite, so some nonzero $t$ works for all maps simultaneously. Transport the form back to $A$ by the scaling isomorphism.

Finally, for $i<j$ and $i+j\le d$, the isomorphism from $i$ to $d-i$ factors through the map from $i$ to $j$, proving injectivity. For $i+j\ge d$ apply duality to obtain surjectivity. This proves SLP.
\end{proof}

\paragraph{Computations and AI use.}
OpenAI models developed the proofs, drafted the manuscript and produced verification code under human direction. The criterion was compared with direct contraction ranks over $\mathbb Q$. Separate checks cover the ranks and ideal generator counts in Section~\ref{sec:pair}. No theorem depends on these computations. No formal verification or independent human peer review is claimed.


\newpage
\begin{thebibliography}{99}
\bibitem{Altafi} N. Altafi, Hilbert functions of Artinian Gorenstein algebras with the strong Lefschetz property, \href{https://arxiv.org/abs/2007.10684}{arXiv:2007.10684}, Theorem 3.2.
\bibitem{ADF} N. Altafi, R. Dinu, S. Faridi, S. K. Masuti, R. M. Mir\'o-Roig, A. Seceleanu and N. Villamizar, Artinian Gorenstein algebras with binomial Macaulay dual generator, \href{https://arxiv.org/abs/2502.18149}{arXiv:2502.18149} (2025).
\bibitem{Open} N. Altafi, R. Dinu, S. K. Masuti, R. M. Mir\'o-Roig, A. Seceleanu and N. Villamizar, New families of Artinian Gorenstein algebras with the weak Lefschetz property, \href{https://arxiv.org/abs/2502.16687}{arXiv:2502.16687} (2025).
\bibitem{Cook} D. Cook II, The Lefschetz properties of monomial complete intersections in positive characteristic, \href{https://arxiv.org/abs/1111.4979}{arXiv:1111.4979} (2011).
\bibitem{DG} R. Di Gennaro and R. M. Mir\'o-Roig, Complete intersection algebras with binomial Macaulay dual generator, \href{https://doi.org/10.1007/s00009-025-02946-8}{Mediterr. J. Math.} (2025).
\bibitem{DLMF} F. W. J. Olver et al., eds., \emph{NIST Digital Library of Mathematical Functions}, \href{https://dlmf.nist.gov/34.3.E19}{Eq. 34.3.19} and \href{https://dlmf.nist.gov/34.3.E5}{Eq. 34.3.5}.
\bibitem{Ikeda} H. Ikeda, Results on Dilworth and Rees numbers of Artinian local rings, \href{https://doi.org/10.4099/math1924.22.147}{Japan. J. Math. (N.S.) \textbf{22}} (1996), 147--158.
\bibitem{KMRR} A. Kyomuhangi, E. Marangone, C. Raicu and E. Reed, Computing the cohomology of line bundles on the incidence correspondence and related invariants, \href{https://arxiv.org/abs/2503.17522}{arXiv:2503.17522} (2025).
\bibitem{MR} R. M. Mir\'o-Roig, The weak Lefschetz property for artinian Gorenstein algebras, \href{https://doi.org/10.1112/blms.70142}{Bull. Lond. Math. Soc. \textbf{57}} (2025), 3211--3222.
\bibitem{Sh} K. Shibata, A characterization of binomial Macaulay dual generators for complete intersections, \href{https://arxiv.org/abs/2503.12407}{arXiv:2503.12407}, version 2 (2026).
\bibitem{Ying} J. Ying, Minimal free resolutions of apolar algebras of binomials, companion manuscript (2026).
\end{thebibliography}
\end{document}